\documentclass[11pt]{article}
\usepackage[a4paper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{cite,enumitem}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,decorations.pathreplacing}
\usepackage[hidelinks,pdfencoding=auto,psdextra]{hyperref}
\usepackage[nameinlink,noabbrev]{cleveref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}

\Crefname{theorem}{Theorem}{Theorems}
\Crefname{lemma}{Lemma}{Lemmas}
\Crefname{proposition}{Proposition}{Propositions}
\Crefname{corollary}{Corollary}{Corollaries}
\Crefname{conjecture}{Conjecture}{Conjectures}
\Crefname{section}{Section}{Sections}
\Crefname{figure}{Figure}{Figures}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\ffr}{\mathfrak f}
\newcommand{\sll}{\mathfrak{sl}}
\newcommand{\cU}{\mathcal U}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\dd}{\,\mathrm d}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\Ad}{Ad}
\DeclareMathOperator{\ad}{ad}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Span}{span}
\DeclareMathOperator{\Lip}{Lip}
\DeclareMathOperator{\Lie}{Lie}

\numberwithin{equation}{section}
\setlist{itemsep=.2em,topsep=.4em}
\hypersetup{pdftitle={A counterexample to Margulis' conjecture on measures invariant under diagonal subgroups},
  pdfauthor={Qiyuan (Alex) Gu},
  pdfsubject={Ergodic measures and orbit closures on the space of unimodular lattices}}
\title{A counterexample to Margulis' conjecture on measures\\
invariant under diagonal subgroups}
\author{Qiyuan (Alex) Gu\thanks{University of Chicago, Chicago, IL, USA.\@ Email: \texttt{phoenix1203@uchicago.edu}.}}
\date{}
\begin{document}
\maketitle

\begin{abstract}
We disprove Margulis' measure classification conjecture for the action
of a two-dimensional nonmaximal diagonal subgroup $H$ of $\SL_{16}(\R)$
on the space of unimodular lattices. We construct an $H$-invariant
ergodic probability measure whose support is a proper, noncompact
minimal set. For every point $x$ in the support, the only closed subgroup
of $\SL_{16}(\R)$ that contains $H$ and has a closed orbit through $x$
is $\SL_{16}(\R)$ itself. Thus the measure is nonalgebraic and no point
of its support admits the one-parameter factor in Margulis' conjecture.
The measure is a weak limit of invariant probabilities on compact
$H$-orbits. We vary one period at a time and use the area of a lattice
parallelogram to bound the time spent in a given compact set near the
ends of each period.
\end{abstract}

\section{Introduction}\label{sec:intro}

Let $G$ be a connected Lie group, $\Gamma$ a lattice in $G$, and $H$ a closed
connected subgroup of $G$. For the action of $H$ on $G/\Gamma$, one can
ask which closed sets occur as orbit closures and which probability
measures are invariant and ergodic. A closed set is \emph{homogeneous}
if it is an orbit of a closed subgroup $F$ of $G$. A measure is
\emph{algebraic} if it is invariant under a closed subgroup that acts
transitively on its support. When $H$ is generated by one-parameter
$\Ad_G$-unipotent subgroups, Ratner's theorems give homogeneity of every orbit
closure and algebraicity of every $H$-invariant ergodic probability
measure~\cite{RatnerMeasure,RatnerOrbit}.

For diagonal actions, Rees constructed nonalgebraic ergodic
probability measures even in rank two. In her example for a cocompact
lattice in $\SL_3(\R)$, a closed orbit of a block diagonal subgroup
has a finite cover on which the diagonal action is the product of the
diagonal flow on a quotient of $\SL_2(\R)$ and translations on a circle.
Taking the product of an invariant measure for the first flow with
normalized length on the circle gives a measure that descends to the
closed orbit~\cite[Section~9, Example~9.3]{EK}.

Margulis~\cite[Section~1.1]{Margulis} asked whether a one-parameter
factor is the only obstruction to algebraicity. Write $F_x$ for the
stabilizer of $x$ in $F$. The following is condition~(b) of his
Conjecture~1.

\medskip
\noindent\textit{Condition (b) at $x$.}
There are a closed connected subgroup $F$ containing $H$ and a continuous
surjective homomorphism $\varphi\colon F\to L$ onto a Lie group such that
$Fx$ and $\varphi(F_x)$ are closed in $G/\Gamma$ and $L$, respectively,
and $\varphi(H)$ is a one-parameter subgroup containing no nonidentity
$\Ad_L$-unipotent element.
\medskip

As Margulis observes~\cite[p.~163, Remark~(a)]{Margulis}, the map
$fx\mapsto\varphi(f)\varphi(F_x)$ intertwines the $H$-action on $Fx$
with the action through $\varphi(H)$ on $L/\varphi(F_x)$. We take
one-parameter here to mean one-dimensional, as in Maucourant's use
of codimension one~\cite[p.~566, Section~3.4]{Maucourant}.
Condition~(b) requires $\varphi(F_x)$ to be closed, with no such
requirement on $\varphi(H)$.

\begin{conjecture}[Margulis {\cite[Section~1.1, Conjecture~2]{Margulis}}]\label[conjecture]{conj:margulis}
Suppose that $H$ is generated by elements $h$ for which all the eigenvalues
of $\Ad_G(h)$ are real. Let $\mu$ be an $H$-invariant ergodic measure on
$G/\Gamma$. If condition~\textup{(b)} fails at every $x\in\supp\mu$, then
$\mu$ is algebraic.
\end{conjecture}

Margulis' orbit closure conjecture~\cite[Section~1.1, Conjecture~1]{Margulis}
asserts that $\overline{Hx}$ is homogeneous whenever (b) fails at $x$, under the same hypotheses
on $H$.
For every $n\ge6$, Maucourant~\cite[Theorem~1, part~(1)]{Maucourant} gave a
counterexample on $\SL_n(\R)/\SL_n(\Z)$ with an $(n-3)$-dimensional
diagonal subgroup. His orbit lies in a closed orbit of a proper block
diagonal subgroup~\cite[Sections~2.2 and~3.4]{Maucourant}.
A nonhomogeneous orbit closure alone does not settle the measure
question. An invariant probability on it may be supported on a smaller
homogeneous set, and (b) must be ruled out at every point of the support.

For the full group of positive diagonal matrices in $\SL_n(\R)$ acting on
$\SL_n(\R)/\SL_n(\Z)$, $n\ge3$, Lindenstrauss and Weiss~\cite[Theorem~1.3]{LW}
proved that any orbit closure containing a compact orbit is homogeneous.
Einsiedler, Katok and Lindenstrauss~\cite[Theorem~1.3]{EKL} proved
algebraicity of an invariant ergodic probability measure if some
one-parameter subgroup acts with positive entropy. For this full
diagonal action, Margulis' conjecture as stated in~\cite[Conjecture~1.1]{EKL}
predicts algebraicity without the entropy assumption. Our counterexample
uses a proper subgroup with four distinct weights.

Set
\[
 G=\SL_{16}(\R),\qquad \Gamma=\SL_{16}(\Z),\qquad X=G/\Gamma .
\]
Thus $X$ is the space of unimodular lattices in $\R^{16}$, with
$x(g)=g\Gamma$ corresponding to $\Lambda(g)=g\Z^{16}$.
The lattice property of $\Gamma$ follows from the theorem of Borel and
Harish-Chandra~\cite[Theorem~7.8]{BHC}. Put
\begin{equation}\label{eq:H}
 d_t=\diag(e^t,e^{-t}),\qquad
 h(t,s)=d_t\otimes d_s\otimes I_4,\qquad
 H=\{h(t,s):(t,s)\in\R^2\}.
\end{equation}
The weights $t+s,t-s,-t+s,-t-s$ each have multiplicity four.
The group $H$ is closed and isomorphic to $\R^2$, and all eigenvalues of $\Ad_G(h)$ are
positive for $h\in H$.

\begin{theorem}\label{thm:main}
There is an $H$-invariant ergodic probability measure $\mu$ on $X$ whose
support $Y$ is a proper noncompact subset of $X$. Every $H$-orbit in $Y$ is
dense in $Y$. Moreover, for every $x\in Y$ and every closed subgroup
$F\le G$,
\begin{equation}\label{eq:closed}
 H\subseteq F\quad\text{and}\quad Fx\text{ closed in }X
 \quad\Longrightarrow\quad F=G .
\end{equation}
\end{theorem}

\begin{corollary}\label[corollary]{cor:disproof}
\Cref{conj:margulis} is false. The support of the measure in
\Cref{thm:main} is nonhomogeneous, and condition~\textup{(b)} fails at
every point of the support.
\end{corollary}
\begin{proof}
If $Y=Fx$ for a closed subgroup $F$, then $H\subseteq F G_x$ by
$H$-invariance of $Y$. Since $G_x$ is discrete and countable, the Baire
category theorem gives a $\gamma\in G_x$ such that $H\cap F\gamma$
contains a nonempty open subset $U$ of $H$. Then $UU^{-1}\subseteq F\cap H$,
so $F\cap H$ is open in $H$. Connectedness gives $H\subseteq F$, and
\eqref{eq:closed} would give $Y=X$.

If (b) held at any $x\in Y$, we would again have $F=G$. The graph
of $\varphi$ is a closed subgroup of $G\times L$, hence a Lie subgroup.
Its projection onto $G$ is a bijective smooth homomorphism and thus
a diffeomorphism~\cite[Theorem~20.12 and Corollary~7.6]{Lee}.
Consequently $\varphi$ is smooth. Since $G$ is connected and $\varphi$
is nontrivial, its differential at the identity is nonzero. The kernel
of the differential is an ideal in the simple Lie algebra $\sll_{16}(\R)$,
so the differential is injective. In particular $H\cap\ker\varphi$ is
discrete. By the first isomorphism theorem for Lie
groups~\cite[Theorem~21.27]{Lee}, $\varphi(H)$ has a unique Lie subgroup
structure and is isomorphic to $H/(H\cap\ker\varphi)$. Its dimension
as a Lie subgroup is therefore two, regardless of whether its image is
closed in $L$. This contradicts~(b).
\end{proof}

We construct $\mu$ by approximating it with invariant probability
measures on compact $H$-orbits. For the full diagonal group, Solan
and Yifrach~\cite[Theorem~1.1]{SY} showed that any countable family
of ergodic invariant probabilities can occur with positive weights
in the ergodic decomposition of a single weak-$*$ limit of compact
orbit measures. Here we need the limit itself to be an ergodic
probability, and we need to control its entire support.

In \Cref{sec:period} we change one period of a compact orbit while
preserving the other. The rational planes in \Cref{sec:choices} let us
choose the associated nilpotent matrices so that together with the
two infinitesimal generators of $H$ they generate $\sll_{16}(\R)$.
In \Cref{sec:limit} we use this fact to prove \eqref{eq:closed} at a
single lattice and establish ergodicity of the limit measure.
In \Cref{sec:support} an area estimate gives minimality of the
support and extends \eqref{eq:closed} to all its points.

\section{Changing one period}\label{sec:period}

Let $V=\R^2\otimes\R^2\otimes\R^4$ with its standard Euclidean metric.
Write $h_1(t)=h(t,0)$ and $h_2(t)=h(0,t)$. For $i=1,2$ put $A_i=h_i'(0)$
and $\bar i=3-i$. We have
\[
 A_i^2=I,\qquad h_i(t)=\cosh(t)I+\sinh(t)A_i.
\]
A period $T_i$ in direction $i$ at $x$ means any $T_i>0$ with
$h_i(T_i)x=x$. We work with points having periods in both directions.
Their $H$-orbits are compact, since the rectangle of side lengths
$T_1,T_2$ maps onto the orbit.

\subsection{A unipotent transformation preserving the lattice}\label{sec:shear}
Fix $i$. Write $V=V_i^+\oplus V_i^-$ for the decomposition into the
$+1$ and $-1$ eigenspaces of $A_i$. Let $D\colon V_i^+\to V_i^-$
be an isomorphism intertwining the restrictions of $A_{\bar i}$. Put
\begin{equation}\label{eq:matrices}
 L=\{(u,Du):u\in V_i^+\},\qquad
 J=\begin{pmatrix}0&D^{-1}\\D&0\end{pmatrix},\qquad
 N=\begin{pmatrix}I&-D^{-1}\\D&-I\end{pmatrix}.
\end{equation}
Both matrices commute with $A_{\bar i}$. The decomposition
$V=L\oplus A_iL$ gives another description of these maps. For $y,z\in L$,
\begin{equation}\label{eq:split}
 J(y+A_i z)=y-A_i z,\qquad N(y+A_i z)=2z .
\end{equation}
In particular, $J^2=I$ and $N^2=0$.

A subspace is \emph{rational} with respect to a lattice $\Lambda$ if it is
spanned by elements of $\Lambda$. A linear map is \emph{rational} with respect
to $\Lambda$ if its matrix in a lattice basis has rational entries.

\begin{lemma}\label[lemma]{lem:integral}
Suppose $x=x(g)$ has periods $T_1,T_2$ and $L$ is rational with respect
to $\Lambda=\Lambda(g)$. Then there are arbitrarily large real $m>0$
such that $(I+mN)\Lambda=\Lambda$.
\end{lemma}
\begin{proof}
For $j=1,2$ the map
\begin{equation}\label{eq:C}
 C_j=\sinh(T_j)A_j=h_j(T_j)-\tfrac1{16}\tr(h_j(T_j))I
\end{equation}
is rational with respect to $\Lambda$, since $h_j(T_j)$ preserves
$\Lambda$. Both summands of $V=L\oplus C_iL$ are rational with
respect to $\Lambda$. By \eqref{eq:split}, $N/(2\sinh T_i)$ sends
$y+C_i z$ to $z$ for $y,z\in L$, so this map is rational as well.
Clearing denominators and taking positive integer multiples gives
arbitrarily large $m$ for which $mN\Lambda\subseteq\Lambda$.
Both $I+mN$ and its inverse $I-mN$ then map $\Lambda$ into itself.
\end{proof}

\subsection{The new period}\label{sec:new-per}
Fix such an $m\ge1$. If $R\ge1$ is an integer multiple of $T_i$, the map
\begin{equation}\label{eq:U}
 U=h_i(R)(I+mN)h_i(R)=
 \begin{pmatrix} aI&-mD^{-1}\\mD&bI\end{pmatrix},
 \qquad a=e^{2R}(1+m),\quad b=e^{-2R}(1-m)
\end{equation}
preserves $\Lambda$. Its two eigenvalues determine a new period. Define
\begin{equation}\label{eq:k}
 2\cosh(2S)=a+b,\quad S>0,\qquad
 \delta=\frac{m}{a-e^{-2S}},\qquad
 k=\frac{I+\delta J}{\sqrt{1-\delta^2}} .
\end{equation}

\begin{lemma}\label[lemma]{lem:step}
The point $x'=k^{-1}x$ has periods $2S$ and $T_{\bar i}$ in
directions $i$ and $\bar i$, respectively. More precisely,
\begin{equation}\label{eq:diagonal}
 k\in G,\qquad U=k h_i(2S)k^{-1},\qquad kA_{\bar i}=A_{\bar i}k .
\end{equation}
The parameters satisfy
\begin{align}
 &R<S,\qquad \tfrac12(1+m)\le e^{2(S-R)}<1+m ,\label{eq:length}\\
 &0<\delta e^{2R}<1,\qquad
 1-\delta e^{2R}\le (1+m)^{-1}\le e^{-2(S-R)} .\label{eq:deltas}
\end{align}
\end{lemma}
\begin{proof}
Since $a+b=2\cosh(2R)+2m\sinh(2R)$, we have $S>R$.
The identity $ab+m^2=1$ gives
\[
 (a-e^{2S})(a-e^{-2S})=m^2 .
\]
Thus $a>e^{2S}$. For the lower bound in \eqref{eq:length}, use
$e^{2S}=a+b-e^{-2S}\ge a-me^{-2R}$.
Since $R\ge1$, this is at least $a/2$.
The identity
\[
 \delta e^{2R}=\frac{m}{1+m-e^{-2(R+S)}}
\]
gives \eqref{eq:deltas}. Now $J$ has two eigenspaces of dimension eight,
so $k$ has determinant one and $k^{-1}=(I-\delta J)/\sqrt{1-\delta^2}$.
Multiplying the blocks of \eqref{eq:U} gives
$U(I+\delta J)=(I+\delta J)h_i(2S)$.
The assertions about periods follow from $Ux=x$ and the commutation
with $A_{\bar i}$.
\end{proof}

\subsection{Displacement and area}\label{sec:area}
The interval $[-R,R)$ has length an integer multiple of $T_i$.
The two remaining intervals in $[-S,S)$ have total length at most
$\log(1+m)$. We estimate the change in the lattice on the middle
interval and the area of a lattice parallelogram near the two
ends (\Cref{fig:period}).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Latex,font=\small]
  \fill[black!14] (-6,0) rectangle (-4.5,.53);
  \fill[black!14] (4.5,0) rectangle (6,.53);
  \draw (-6,0) rectangle (6,.53);
  \foreach \j in {-4.5,-3,-1.5,0,1.5,3,4.5}{
    \draw (\j,0)--(\j,.53);
  }
  \foreach \j/\lab in {-6/-S,-4.5/-R,0/0,4.5/R,6/S}{
    \draw (\j,0)--(\j,-.11) node[below] {$\lab$};
  }
  \draw[decorate,decoration={brace,amplitude=4pt}] (-4.5,.61)--(4.5,.61)
      node[midway,above=5pt] {$2q$ periods of length $T_i$};
  \draw[<->] (0,-.78)--(1.5,-.78) node[midway,below=1pt] {$T_i$};
  \draw[thin] (1.5,0)--(1.5,-.87);
  \foreach \j in {-5.25,5.25}{
    \draw[->] (\j,1.02)--(\j,.57);
    \node[above] at (\j,1.02) {$S-R$};
  }
\end{tikzpicture}
\caption{One period of the orbit of $x'$ under $h_i$, with $R=qT_i$ and
$q=3$. On $[-R,R)$ the bound in \eqref{eq:displacement} decays
exponentially with the distance from $\{-R,R\}$. On the shaded intervals
the area bound in \eqref{eq:area} decays exponentially towards the
endpoints $\pm S$.}\label{fig:period}
\end{figure}

Write $\norm{\cdot}$ for the Euclidean norm and its operator norm. Conjugating $J$ by $h_i(t)$
multiplies its off-diagonal blocks by $e^{2t}$ and $e^{-2t}$.
Consequently \eqref{eq:deltas} gives, for $t\in\R$,
\begin{equation}\label{eq:displacement}
 \norm{h_i(t)k^{\pm1}h_i(-t)-I}\le C e^{-2(R-\abs{t})}.
\end{equation}
Here $C$ can be chosen uniformly when $\norm{J}$ is bounded.
Indeed the diagonal error is $O(\delta^2)$ and the off-diagonal
blocks have norm $O(\norm{J}\delta e^{2\abs{t}})$.
Since $k$ commutes with $h_{\bar i}(s)$, the matrix $h_i(t)k^{-1}h_i(-t)$
also sends $h_i(t)h_{\bar i}(s)x$ to $h_i(t)h_{\bar i}(s)x'$ for
every $s$.

To estimate areas, put
\[
 \beta(x(g))=\min\big\{\norm{v}:0\ne v\in
                  (\textstyle\bigwedge^2g)\bigwedge^2\Z^{16}\big\}.
\]
On a compact subset of $X$ this function has a positive lower bound.
Indeed, lattice bases can be chosen continuously in a neighborhood of
each point, with inverses bounded on smaller neighborhoods. Also
\begin{equation}\label{eq:beta}
 \beta(Ez)\le\norm{E}^2\beta(z)\qquad(E\in G,\ z\in X).
\end{equation}

\begin{lemma}\label[lemma]{lem:area}
Suppose $L$ contains a plane $P$ on which $A_{\bar i}$ has eigenvalues
$1,-1$, and $P$ contains two independent vectors of $\Lambda$ of norm
at most $B$. For every $s\in\R$ and $R\le\abs{t}\le S$ we have
\begin{equation}\label{eq:area}
 \beta\big(h_i(t)h_{\bar i}(s)x'\big)\le C_0 e^{-2(\abs{t}-R)}
\end{equation}
with $C_0$ depending only on $B$.
\end{lemma}
\begin{proof}
First take $R\le t\le S$. Since $h_i(-R)$ preserves $\Lambda$, we may
apply it to the two given vectors before applying $k^{-1}$.
For $(u,Du)\in P$,
\[
 h_i(t)k^{-1}h_i(-R)(u,Du)
 =\frac{1}{\sqrt{1-\delta^2}}
 \begin{pmatrix}
 e^{t-R}(1-\delta e^{2R})u\\[2pt]
 e^{-(t-R)}(1-\delta e^{-2R})Du
 \end{pmatrix}.
\]
By \eqref{eq:deltas} the first scalar in the column is bounded by
$e^{t-R-2(S-R)}\le e^{-(t-R)}$, and the second by $e^{-(t-R)}$.
The prefactor is uniformly bounded. For $-S\le t\le-R$ use $h_i(R)$
instead. This interchanges the two scalar factors with $t$ replaced
by $\abs t$.

The map $h_{\bar i}(s)$ commutes with all three factors in the product
and has determinant one on $P$. It therefore fixes the exterior
product of the two original vectors. Applying the preceding norm estimate
on $P$ to both vectors proves \eqref{eq:area}.
\end{proof}

\section{Rational planes and generators of the Lie algebra}\label{sec:choices}

At each change of period we need a plane satisfying \Cref{lem:area}.
At the same time, the matrices $N$ in \eqref{eq:matrices} must generate
$\sll(V)$ together with $A_1,A_2$. To satisfy both conditions we assign
two of the four basis vectors of the last tensor factor to each
direction. Varying the map $D$ on one of them leaves a plane
available for the area estimate on the other.

\subsection{Four planes}\label{sec:four}
Let $e_+,e_-$ be the usual basis of $\R^2$ and $f_1,\ldots,f_4$ the usual
basis of $\R^4$. Write $I_1=\{1,2\}$ and $I_2=\{3,4\}$. For $1\le r\le4$
put $w_r=e_+\otimes e_+\otimes f_r$ and
\[
 P_r(g)=
 \begin{cases}
 g(e_+\otimes\R^2\otimes f_r),&r\in I_1,\\
 g(\R^2\otimes e_+\otimes f_r),&r\in I_2 .
 \end{cases}
\]
In each plane the images under $g$ of two standard basis vectors give
a lattice basis. The relation we will preserve is
\begin{equation}\label{eq:planes}
 P_r(g)=\Span\{gw_r,A_{\bar i}gw_r\}
       \qquad (r\in I_i,\ i=1,2).
\end{equation}
It implies that $A_{\bar i}$ exchanges the displayed generators, so
its restriction has eigenvalues $1,-1$.

A convenient initial lattice is given by
\begin{equation}\label{eq:initial}
 \lambda=\frac{3+\sqrt5}{2},\qquad
 B=\frac{1}{\sqrt{\lambda-\lambda^{-1}}}
     \begin{pmatrix}1&-\lambda\\1&-\lambda^{-1}\end{pmatrix},
 \qquad g_0=B\otimes B\otimes I_4 .
\end{equation}
Indeed $\det B=1$ and
$d_{\log\lambda}B=B\left(\begin{smallmatrix}0&1\\-1&3\end{smallmatrix}\right)$.
Thus $x_0=x(g_0)$ has periods $\log\lambda$ in both directions.
Each $g_0w_r$ has the same nonzero multiple of $f_r$ in all four
weight spaces, which gives \eqref{eq:planes} at $g_0$.

\subsection{Choosing the linear maps}\label{sec:graphs}
Write $V_{\varepsilon_1,\varepsilon_2}$ for the common eigenspace on
which $A_1,A_2$ have respective eigenvalues $\varepsilon_1,\varepsilon_2
\in\{+1,-1\}$. We identify each such space with $\R^4$ using the last
tensor factor. For a fixed $i$, decompose each $V_i^\pm$ according to
the sign $j$ of the eigenvalue of $A_{\bar i}$. In these coordinates
$D$ in \eqref{eq:matrices} has two $4\times4$ blocks $D_+,D_-$.

\begin{lemma}\label[lemma]{lem:choice}
There are a compact neighborhood $\cU$ of $g_0$ in $G$ and a finite
family of pairs $(i(\rho),D_\rho)$, where $i=i(\rho)\in\{1,2\}$ and
$D_\rho(g)\colon V_i^+\to V_i^-$ is an isomorphism of the above form
depending continuously on $g\in\cU$. Denote its graph by $L_\rho(g)$
and the matrices in \eqref{eq:matrices} by $J_\rho(g),N_\rho(g)$.
For every $g\in\cU$ we have
\begin{equation}\label{eq:lie}
 \Lie\langle A_1,A_2,N_\rho(g)\text{ for all }\rho\rangle=\sll(V).
\end{equation}
If $x(g)$ has periods in both directions and $g$ satisfies
\eqref{eq:planes}, then, for each $\rho$,
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
 \item $L_\rho(g)$ is rational with respect to $\Lambda(g)$,
 \item $L_\rho(g)$ contains $P_\ell(g)$ for some $\ell\in I_i$, and
 \item $J_\rho(g)$ preserves $P_r(g)$ for every $r\in I_{\bar i}$.
\end{enumerate}
\end{lemma}

\begin{proof}
We first choose real matrices for which \eqref{eq:lie} holds. For each
$i$ take the identity in both blocks. Also take the pairs of blocks
\begin{equation}\label{eq:list}
 D_j^0=I_4+\tfrac12 E_{uv},\qquad D_{-j}^0=I_4
 \quad(j\in\{+,-\},\ v\in I_i,\ 1\le u\le4),
\end{equation}
where $E_{uv}$ denotes a matrix unit. Let $\rho$ index these choices,
including the identity choice for each $i$. For that choice fix either
$v\in I_i$. In all cases write $\ell$ for the other element of $I_i$.

The operator $\ad A_i$ acts on the two off-diagonal blocks of
\eqref{eq:matrices} with eigenvalues $2$ and $-2$, and vanishes
on the diagonal blocks. Its spectral projections are polynomials in
$\ad A_i$. Apply the projections for $2$ and $-2$ to $N$ and subtract
the corresponding projections for $D_+=D_-=I_4$. In each case only
the block indexed by $j$ remains, and it is a nonzero multiple of $E_{uv}$.
Indeed,
$(I_4+E_{uv}/2)^{-1}-I_4$ is $-E_{uv}/2$ if $u\ne v$ and $-E_{uv}/3$
if $u=v$.

Label a basis vector of $V$ by $(\varepsilon_1,\varepsilon_2,r)$.
The matrix units just obtained carry a vector with $r\in I_i$ to a
vector with the $i$th sign reversed, the other sign fixed, and arbitrary
last index. These arrows form a strongly connected directed graph
(\Cref{fig:weights}). Indeed, the first sign to change is determined
by the starting index. After that move, choose a sequence of sign changes
leading to the target signs. The last index at each step can be chosen
to allow the next change, and at the end it can be chosen to be the
target index. Along a simple directed path, successive Lie brackets
give the matrix unit from the initial to the final vertex. The
brackets $[E_{ab},E_{ba}]=E_{aa}-E_{bb}$ span the traceless diagonal
matrices. This proves \eqref{eq:lie} for the initial choices of $D$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,>=Latex,box/.style={draw,minimum width=2.1cm,minimum height=1.18cm}]
  \foreach \x/\y/\s in {-3/1.35/{+,+},3/1.35/{-,+},-3/-1.35/{+,-},3/-1.35/{-,-}}{
    \node[box] at (\x,\y) {$V_{\s}$};
  }
  \foreach \y in {-1.35,1.35}{
    \draw[->] (-1.95,\y+.16)--(1.95,\y+.16);
    \draw[<-] (-1.95,\y-.16)--(1.95,\y-.16);
    \node at (0,\y+.46) {$v\in I_1,\; u\in I_1\cup I_2$};
  }
  \foreach \x in {-3,3}{
    \draw[->] (\x-.16,.76)--(\x-.16,-.76);
    \draw[<-] (\x+.16,.76)--(\x+.16,-.76);
  }
  \node at (0,0) {$v\in I_2,\; u\in I_1\cup I_2$};
  \draw[thin,dotted] (-2,0)--(-2.8,0) (2,0)--(2.8,0);
\end{tikzpicture}
\caption{The four common eigenspaces $V_{\varepsilon_1,\varepsilon_2}$.
Each arrow represents the matrix units with source index $v$ and target
index $u$ as indicated. The choice of $u$ determines which sign may be
changed at the next step.}\label{fig:weights}
\end{figure}

To make the graphs rational with respect to $\Lambda(g)$, put
$y_\rho^0=(u_0,D^0u_0)$,
where the component of $u_0$ in each summand of $V_i^+$ is $f_v$.
Set $z_\rho^0=g_0^{-1}y_\rho^0$. For $z_\rho$ near $z_\rho^0$ define
\begin{equation}\label{eq:graph}
 L_\rho(g)=
 \Span\{y,A_{\bar i}y:y\in\{gw_r:r\ne v\}\cup\{gz_\rho\}\}.
\end{equation}
When $g=g_0$ and $z_\rho=z_\rho^0$, this is the graph of $D^0$.
Indeed $D^0_j f_r=f_r$ for $r\ne v$, and taking the sum and
difference of $y$ and $A_{\bar i}y$ separates the two eigenspaces
of $A_{\bar i}$. Both projections of the graph onto $V_i^\pm$
are isomorphisms. They remain so for small perturbations of $g$
and the $z_\rho$. Hence \eqref{eq:graph} defines $D_\rho(g)$
continuously. Invariance under $A_{\bar i}$ gives the required
block decomposition.

The same perturbations preserve \eqref{eq:lie} if they are sufficiently
small. Indeed, a basis of $\sll(V)$ chosen among the generators and
their iterated Lie brackets remains linearly independent by continuity.
We may therefore fix $z_\rho\in\Q^{16}$ close to $z_\rho^0$ for each
$\rho$, then choose a compact neighborhood $\cU$ of $g_0$ on which both
projections are isomorphisms and \eqref{eq:lie} holds.

Whenever both periods exist we may replace $A_{\bar i}$ in
\eqref{eq:graph} by the rational map $C_{\bar i}$ from \eqref{eq:C},
proving~(i). For~(ii), $gw_\ell$ and $A_{\bar i}gw_\ell$ belong to
$L_\rho(g)$ and span $P_\ell(g)$ by \eqref{eq:planes}. Finally, for
$r\in I_{\bar i}$, the vectors $gw_r$ and $A_i gw_r$ span $P_r(g)$
and belong to the two eigenspaces of $J_\rho(g)$ by \eqref{eq:split}.
This proves~(iii).
\end{proof}

\subsection{The sequence of compact orbits}\label{sec:sequence}
Choose a sequence $\rho_n$, $n\ge0$, by repeating the finite list of
\Cref{lem:choice} in a fixed order. Take $\eta>0$ so that the closed
$\eta$-ball about $g_0$ in the operator norm, relative to $G$, lies in
$\cU$. Start with \eqref{eq:initial} and $T_{0,1}=T_{0,2}=\log\lambda$.
At step $n$ let
\[
 i=i(\rho_n),\qquad N_n=N_{\rho_n}(g_n),\qquad
 p_n=\max(1,T_{n,1},T_{n,2}).
\]
By \Cref{lem:integral} choose $m_n\ge n+1$ such that
$(I+m_nN_n)\Lambda(g_n)=\Lambda(g_n)$. Then take $R_n$ a sufficiently large positive
integer multiple of $T_{n,i}$. With $S_n,k_n$ given by \eqref{eq:k}, set
\begin{equation}\label{eq:iterate}
 g_{n+1}=k_n^{-1}g_n,\quad x_n=x(g_n),\quad
 T_{n+1,i}=2S_n,\quad T_{n+1,\bar i}=T_{n,\bar i}.
\end{equation}
More precisely, with $R_{-1}=0$, impose
\begin{equation}\label{eq:growth}
 \begin{gathered}
 R_n>R_{n-1}+1,\qquad R_n>8p_n,\qquad
 \frac{1+\log(1+m_n)}{R_n}\le 2^{-n}e^{-8p_n},\\
 \norm{g_{n+1}-g_n}<2^{-n-2}\eta .
 \end{gathered}
\end{equation}
The last inequality is possible by \eqref{eq:displacement} at $t=0$.
All constants in \eqref{eq:displacement} and \eqref{eq:area} can be chosen
uniformly, since the finite family varies continuously on $\cU$ and the
two lattice vectors spanning $P_\ell(g)$ are columns of $g$.

These choices can be continued indefinitely. Indeed, the last inequality
in \eqref{eq:growth} keeps the sequence in $\cU$.
\Cref{lem:step} gives the two periods in \eqref{eq:iterate}.
For $r\in I_i$, relation \eqref{eq:planes} persists by commutation of
$k_n$ with $A_{\bar i}$. For $r\in I_{\bar i}$ the plane $P_r(g_n)$
is unchanged by $k_n^{-1}$, by \Cref{lem:choice}(iii). More precisely,
$g_n w_r$ is a $+1$ eigenvector of $J_{\rho_n}(g_n)$, so $g_{n+1}w_r$ is
a nonzero multiple of $g_nw_r$. Thus \eqref{eq:planes} persists for
these indices as well.

The periods in each direction are nondecreasing and tend to infinity,
since both directions occur infinitely often. The bound
$\norm{g_{n+1}-g_n}\ll e^{-2R_n}$ and the first inequality in
\eqref{eq:growth} give a limit $g_*\in\cU$ with
\begin{equation}\label{eq:limit}
 x_*=x(g_*),\qquad B_n=g_*g_n^{-1}=I+O(e^{-2R_n}).
\end{equation}

\section{The limiting lattice and the invariant measure}\label{sec:limit}

The periods of $x_n$ give approximate returns of $x_*$. We use them
to prove \eqref{eq:closed} for $x_*$. We then show that the invariant
probability measures on $Hx_n$ converge to an ergodic probability
measure supported on $\overline{Hx_*}$.

\subsection{Closed orbits through the limiting lattice}

\begin{proposition}\label[proposition]{prop:closed}
Let $F$ be a closed subgroup of $G$ containing $H$. If $Fx_*$ is closed,
then $F=G$.
\end{proposition}
\begin{proof}
For a closed orbit, any sequence $z_j\in Fx_*$ tending to $x_*$ can be
written $z_j=v_jx_*$ with $v_j\in F$ tending to $I$. To see this, take
an identity neighborhood $U$ in $F$ and a compact neighborhood $W$ with
$W^{-1}W\subset U$. Countably many translates of $Wx_*$ cover the locally
compact space $Fx_*$. By the Baire category theorem $Wx_*$ contains
a relative neighborhood of some $wx_*$, $w\in W$. Translating by $w^{-1}$
gives a relative neighborhood of $x_*$ in $Ux_*$. Applying this to a
decreasing neighborhood basis gives the assertion.

For $j=1,2$ write
\[
 \gamma_{n,j}=g_n^{-1}h_j(T_{n,j})g_n\in\Gamma,\qquad
 b_{n,j}=g_*\gamma_{n,j}g_*^{-1}=B_n h_j(T_{n,j})B_n^{-1}.
\]
Since $b_{n,j}$ fixes $x_*$, the matrix $h_j(T_{n,j}) b_{n,j}^{-1}$
sends $x_*$ to $h_j(T_{n,j})x_*$. Moreover,
\begin{equation}\label{eq:return}
 h_j(T_{n,j}) b_{n,j}^{-1}
 =h_j(T_{n,j})B_n h_j(-T_{n,j})B_n^{-1}
 =I+O(e^{2p_n-2R_n}).
\end{equation}
Here we used \eqref{eq:limit} and $T_{n,j}\le p_n$.
By the first paragraph there are $v_{n,j}\in F$ tending to $I$ with
$v_{n,j}x_*=h_j(T_{n,j})x_*$. Hence
$v_{n,j}^{-1}h_j(T_{n,j})b_{n,j}^{-1}$ lies in the discrete stabilizer
of $x_*$ and tends to $I$. It must eventually equal $I$. Since $H\subseteq F$,
we have $b_{n,j}\in F$ for both $j$ and all large $n$.

Now let $i=i(\rho_n)$ and $q_n=R_n/T_{n,i}$. Equations
\eqref{eq:U}, \eqref{eq:diagonal} and \eqref{eq:iterate} give
\[
 \gamma_{n+1,i}=\gamma_{n,i}^{q_n}
    (I+m_n g_n^{-1}N_n g_n)\gamma_{n,i}^{q_n}.
\]
Conjugating by $g_*$ and removing the two powers of $b_{n,i}$ yields
\begin{equation}\label{eq:Z}
 I+m_n Z_n\in F,\qquad Z_n=B_n N_n B_n^{-1},\qquad Z_n^2=0
\end{equation}
for all sufficiently large $n$.

By the closed subgroup theorem~\cite[Theorem~20.12]{Lee}, $F$ is a Lie
subgroup. Its Lie algebra $\ffr$ is invariant under $\Ad(F)$. For
$W\in\ffr$, conjugating by the matrix in \eqref{eq:Z} and its inverse
and subtracting gives
\[
 (I+m_n Z_n)W(I-m_n Z_n)-(I-m_n Z_n)W(I+m_n Z_n)
       =2m_n[Z_n,W]\in\ffr .
\]
Thus $\ffr$ is invariant under $\ad Z_n$. For every fixed $\rho$,
along the subsequence with $\rho_n=\rho$ we have $Z_n\to N_\rho(g_*)$.
It follows that $\ffr$ is invariant under every $\ad N_\rho(g_*)$,
as well as under $\ad A_1$ and $\ad A_2$. By \eqref{eq:lie} it is an
ideal in $\sll(V)$. This ideal contains $A_1$, so simplicity gives
$\ffr=\sll(V)$. Since $G$ is connected, $F=G$.
\end{proof}

\subsection{Convergence of the periodic orbit measures}

Give $G$ the right-invariant Riemannian metric determined at $I$ by
the Frobenius inner product. The quotient metric $d$ on $X$ is proper.
Indeed, the metric on $G$ is complete by right invariance, so its
closed balls are compact by the Hopf--Rinow theorem. A closed ball
of radius $r$ in $X$ is contained in the image of the closed ball of
radius $r+1$ about any lift of its center. Right invariance and local
coordinates at $I$ give
\begin{equation}\label{eq:distance}
 d(Ez,z)\ll \norm{E-I}\qquad(z\in X,\ E\text{ near }I).
\end{equation}
Also $h(t,s)$ acts with Lipschitz constant at most $e^{2(\abs t+\abs s)}$,
since its derivative in right-invariant coordinates is $\Ad(h(t,s))$.

Let $\mu_n$ be the $H$-invariant probability measure on $Hx_n$. Write
$Q_n=[0,T_{n,1})\times[0,T_{n,2})$ and
\[
 M_nf(z)=\frac1{\abs{Q_n}}\int_{Q_n} f(h(u)z)\dd u,\qquad
 \mu_n(f)=M_nf(x_n).
\]
The normalized Lebesgue measure on $Q_n$ projects to $\mu_n$, since
the period lattice contains $T_{n,1}\Z\times T_{n,2}\Z$. In particular
$M_nf$ is constant on $Hx_n$, even when $Q_n$ covers this orbit more
than once.

\begin{proposition}\label[proposition]{prop:measure}
The sequence $(\mu_n)$ converges weakly to an $H$-invariant ergodic
probability measure $\mu$ on $X$.
\end{proposition}
\begin{proof}
For a bounded Lipschitz function $f$ put
$\norm{f}_{\mathrm{BL}}=\norm{f}_\infty+\Lip(f)$.
At step $n$, abbreviate $R=R_n$ and $S=S_n$. In computing
$\mu_{n+1}(f)$ we may use $[-S,S)$ in direction $i=i(\rho_n)$.
Replacing $x_{n+1}$ by $x_n$ in the average over $[-R,R)$ gives exactly
$\mu_n(f)$, since $2R$ is a multiple of $T_{n,i}$ and the other period
is unchanged. The difference of the two integrands over this interval is
bounded by
\[
 C'\norm{f}_{\mathrm{BL}}e^{-2(R-\abs t)}
\]
uniformly in the other coordinate. This follows from
\eqref{eq:displacement} and \eqref{eq:distance} for small displacements,
and from $2\norm f_\infty$ for the remaining ones after increasing $C'$.
Since $\int_{-R}^R e^{-2(R-\abs t)}\dd t\le1$, we get
\begin{align*}
 \abs{\mu_{n+1}(f)-\mu_n(f)}
 &\le \frac{C'}{2S}\norm f_{\mathrm{BL}}
      +2\frac{S-R}{S}\norm f_\infty\\
 &\ll \frac{1+\log(1+m_n)}{R_n}\norm f_{\mathrm{BL}}
 \le 2^{-n}e^{-8p_n}\norm f_{\mathrm{BL}},
\end{align*}
where the last line uses \eqref{eq:length} and \eqref{eq:growth}.
Summing and using monotonicity of $p_n$, we obtain
\begin{equation}\label{eq:bl}
 \abs{\mu_j(f)-\mu_n(f)}
 \le C'' 2^{-n}e^{-8p_n}\norm f_{\mathrm{BL}}\qquad(j\ge n).
\end{equation}

To see that the sequence is tight, fix $\varepsilon>0$ and choose $n$
with $2C''2^{-n}e^{-8p_n}<\varepsilon$. The function
$f_n=\max(0,1-d(\,\cdot\,,Hx_n))$ is supported on the compact set
$\{z\in X:d(z,Hx_n)\le1\}$. It satisfies $\mu_n(f_n)=1$ and
$\norm{f_n}_{\mathrm{BL}}\le2$. Thus $\mu_j(f_n)>1-\varepsilon$
for $j\ge n$ by \eqref{eq:bl}. The finitely many earlier measures have
compact support.

By Prokhorov's theorem~\cite[Theorem~5.1]{Billingsley} there is a
weakly convergent subsequence. By \eqref{eq:bl}, any two subsequential
limits agree on bounded Lipschitz functions. These determine a finite
measure, since $\max(0,1-kd(\,\cdot\,,C))$ decreases to $\mathbf 1_C$
as $k\to\infty$ for every nonempty closed set $C$. Hence the whole
sequence converges weakly to a probability measure $\mu$. Invariance
passes to the weak limit.

For ergodicity, let $f$ again be bounded and Lipschitz. We have
$\Lip(M_nf)\le e^{4p_n}\Lip(f)$. Apply \eqref{eq:bl} with $j\to\infty$
to the function $\abs{M_nf-\mu_n(f)}$, which vanishes on $Hx_n$. We find
\[
 \int_X \abs{M_nf-\mu_n(f)}\dd\mu
 \le C'' 2^{-n}e^{-8p_n}
       \big(2\norm f_\infty+e^{4p_n}\Lip(f)\big)\longrightarrow0.
\]
In particular $M_nf\to\mu(f)$ in $L^1(\mu)$. If $B$ is an invariant
measurable set modulo null sets, invariance and Fubini's theorem give
$\int_B f\dd\mu=\int_B M_nf\dd\mu$. Passing to the limit gives
$\int_B f\dd\mu=\mu(B)\mu(f)$, so the restriction of $\mu$ to $B$
equals $\mu(B)\mu$. Evaluating at $B$ gives $\mu(B)=\mu(B)^2$.
\end{proof}

Write $Y=\supp\mu$. For every $x\in Y$ there are points $z_j\in Hx_j$
with $z_j\to x$. Indeed, every open neighborhood of $x$ has positive
$\mu_j$-measure for all large $j$ by the Portmanteau
theorem~\cite[Theorem~2.1(iv)]{Billingsley}. Take $z_j=h(u_j)x_j$ with
$u_j\in Q_j$. Then
\begin{equation}\label{eq:approx}
 h(u_j)x_*=h(u_j)B_jh(-u_j)z_j,\qquad
 \norm{h(u_j)B_jh(-u_j)-I}\ll e^{4p_j-2R_j}\longrightarrow0.
\end{equation}
It follows that $Y\subseteq\overline{Hx_*}$. The opposite inclusion
and minimality of $Y$ will follow from a uniform return estimate.

\section{Minimality of the support}\label{sec:support}

For $x\in Y$ we prove that $x_*\in\overline{Hx}$. The end intervals
in \Cref{fig:period} occupy a vanishing proportion of the period, but
points from those intervals may still converge to points of $Y$.
We use two estimates. If $\abs t$ is close to $R_n$, reducing $t$
modulo the previous period in that direction gives a value close to
zero. If $\abs t$ is much larger than $R_n$ but at most $S_n$,
\Cref{lem:area} gives a short vector in the exterior square of the
lattice.

\subsection{Successive reductions modulo the periods}

Fix integers $J>M$ and $z=h(u_J)x_J$ with $u_J\in\R^2$.
Write $i_n=i(\rho_n)$. For $n=J-1,\ldots,M$ obtain $u_n$ from $u_{n+1}$
by reducing only its $i_n$ coordinate modulo $2S_n$ to $[-S_n,S_n)$.
Put
\[
 t_n=(u_n)_{i_n},\qquad r_n=R_n-\abs{t_n},\qquad
 E_n=h_{i_n}(t_n)k_n^{-1}h_{i_n}(-t_n).
\]
In particular $r_n<0$ precisely when $\abs{t_n}>R_n$.
By \eqref{eq:iterate} and commutation in the other direction,
\[
 h(u_{n+1})x_{n+1}=h(u_n)x_{n+1}=E_n h(u_n)x_n .
\]
Hence
\begin{equation}\label{eq:factor}
 z=E_{J-1}\cdots E_M h(u_M)x_M,\qquad
 \norm{E_n-I}\le C e^{-2r_n}.
\end{equation}

\begin{lemma}\label[lemma]{lem:mod}
If $M\le a<b<J$ and $i_a=i_b$, then
\[
 \abs{r_b}<R_a/2\quad\Longrightarrow\quad
 \abs{t_a}=\abs{r_b}\quad\text{and}\quad r_a>R_a/2.
\]
\end{lemma}
\begin{proof}
In the common direction let $c$ be the last index before $b$ with
$i_c=i_b$. Then $c\ge a$ and the period just before step $b$ is $2S_c$.
Thus $R_b$ is an integer multiple of $2S_c$. As the index decreases,
the next reduction in this direction takes $t_b=\pm(R_b-r_b)$
modulo $2S_c$. The result is $\mp r_b$, since $\abs{r_b}<R_a/2<S_c$.
Every subsequent reduction in this direction down to index $a$ uses
a half-period at least $S_a>R_a$, so the value remains unchanged.
\end{proof}

\begin{lemma}\label[lemma]{lem:compact}
For every compact set $K\subset X$ there are constants $B_K$ and $M_K$
such that for $J>M\ge M_K$ and $z\in K\cap Hx_J$ the following hold.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
 \item All $r_n$ are at least $-B_K$.
 \item In each direction there is at most one index $n$ with $r_n<R_M/2$.
 \item The remaining indices satisfy
 \[
   \sum_{\substack{M\le n<J\\r_n\ge R_M/2}}e^{-2r_n}\ll e^{-R_M}.
 \]
\end{enumerate}
\end{lemma}
\begin{proof}
For any $u\ge0$ we first bound the sum over $r_n\ge u$.
Those with $r_n\ge R_n/2$ contribute at most $\sum_{n\ge M}e^{-R_n}$.
In each direction list the indices with $u\le r_n<R_n/2$ in increasing
order. If $a<b$ are successive in the list, then $r_b\ge R_a/2$ by
\Cref{lem:mod}. Bounding each term after the first in terms of its predecessor gives
\begin{equation}\label{eq:positive}
 \sum_{\substack{M\le n<J\\r_n\ge u}} e^{-2r_n}
 \le 2e^{-2u}+2\sum_{n\ge M}e^{-R_n}.
\end{equation}
Taking $u=R_M/2$ proves (iii), since $R_{n+1}>R_n+1$. With $u=0$,
\eqref{eq:factor} gives a uniform upper bound $C_1$ for
$\sum_{r_n\ge0}\log\norm{E_n}$.

Suppose now that $r_n<0$. By \Cref{lem:area},
$\beta(h(u_n)x_{n+1})\le C_0e^{2r_n}$.
Multiplying $h(u_n)x_{n+1}$ by $E_{J-1}\cdots E_{n+1}$ gives $z$.
Therefore \eqref{eq:beta} yields
\[
 0<\inf_K\beta\le\beta(z)
 \le C_0e^{2r_n}\prod_{n<j<J}\norm{E_j}^2.
\]
Using the bound $C_1$ and $\norm{E_j}\le1+Ce^{-2r_j}$, we obtain
\begin{equation}\label{eq:negative}
 \abs{r_n}\le D_K+
 \sum_{\substack{n<j<J\\r_j<0}}
       \big(\log(1+C)+2\abs{r_j}\big)
\end{equation}
for a constant $D_K\ge0$ independent of $M,J$ and $z$.

List the negative $r_n$ in decreasing order of their indices.
By \eqref{eq:negative} the first has absolute value at most $D_K$,
and the second at most $3D_K+\log(1+C)$. One more substitution bounds
the absolute values of the first three, if present, by
$B_K=9D_K+4\log(1+C)$. Choose $M_K$ so that $R_{M_K}>2B_K$.
If there were three such terms for $M\ge M_K$, two would have the same
direction. \Cref{lem:mod} would force the one with smaller index to be
positive, a contradiction. This proves (i). Finally, two indices
$a<b$ in the same direction with $r_a,r_b<R_M/2$ would satisfy
$\abs{r_b}<R_M/2\le R_a/2$ by (i), again contradicting
\Cref{lem:mod}. This proves (ii).
\end{proof}

\subsection{A uniform return estimate}

\begin{proposition}\label[proposition]{prop:uniform}
Fix a compact set $K\subset X$. There are numbers $\epsilon_M\to0$ such
that for all sufficiently large $M$, every $J>M$ and every
$z\in K\cap Hx_J$, there is a $w\in\R^2$ with
\begin{equation}\label{eq:uniform}
 \abs{w_i}\le2T_{M,i}\quad(i=1,2),\qquad
 d(h(w)z,x_M)\le\epsilon_M .
\end{equation}
\end{proposition}
\begin{proof}
Use the reductions in \eqref{eq:factor}. For each direction $i$, there
is at most one index $n$ with $i_n=i$ and $r_n<R_M/2$, by
\Cref{lem:compact}(ii). If such an index exists, choose the sign of
$w_i$ opposite to that of $t_n$. Otherwise either sign will do.
With this choice we can arrange that
\[
 T_{M,i}\le\abs{w_i}\le 2T_{M,i},\qquad
 w_i+(u_M)_i\in T_{M,i}\Z
\]
because the allowed interval has length $T_{M,i}$.
Consequently $h(w+u_M)x_M=x_M$.

On multiplying \eqref{eq:factor} by $h(w)$ on the left, each $E_n$ is
replaced by its conjugate
\[
 E_n'=h(w)E_nh(-w)
   =h_{i_n}(t_n+w_{i_n})k_n^{-1}h_{i_n}(-t_n-w_{i_n}).
\]
No further reductions modulo the periods are made. At each of the
at most two exceptional indices,
$\abs{t_n}>R_M/2>2p_M\ge\abs{w_{i_n}}$. The sign choice gives
\[
 R_n-\abs{t_n+w_{i_n}}=r_n+\abs{w_{i_n}}
 \ge -B_K+T_{M,i_n}.
\]
At every other index the corresponding lower bound is $r_n-2p_M$.
It follows from \eqref{eq:displacement} and \Cref{lem:compact}(iii) that
\[
 \sum_{n=M}^{J-1}\norm{E_n'-I}
 \ll e^{2B_K-2\min_i T_{M,i}}+e^{4p_M-R_M}\longrightarrow0
\]
uniformly in $J,z$. Both periods tend to infinity and $R_M>8p_M$.
Writing $\sigma=\sum_{n=M}^{J-1}\norm{E_n'-I}$, we have
$\norm{E_{J-1}'\cdots E_M'-I}\le e^\sigma-1$ by expanding the product.
Since $h(w)z=E_{J-1}'\cdots E_M'x_M$, \eqref{eq:distance} proves
the assertion.
\end{proof}

\begin{proof}[Proof of \Cref{thm:main}]
Take the probability measure $\mu$ of \Cref{prop:measure}. Fix $x\in Y$,
choose $z_J\in Hx_J$ tending to $x$, and take a compact neighborhood $K$
of $x$. For each fixed sufficiently large $M$, apply \Cref{prop:uniform}
to the $z_J$ in $K$ with $J>M$. The translating vectors lie in a compact
rectangle depending only on $M$. Passing to a subsequence as $J\to\infty$
gives $w^{(M)}$ with
\[
 d\big(h(w^{(M)})x,x_M\big)\le\epsilon_M .
\]
Letting $M\to\infty$ gives $x_*\in\overline{Hx}$. Since $Y$ is closed
and $H$-invariant, \eqref{eq:approx} now yields
\[
 Y\subseteq\overline{Hx_*}\subseteq\overline{Hx}\subseteq Y .
\]
This proves minimality.

If $H\subseteq F$ and $Fx$ is closed, then $x_*\in Fx$ and hence
$Fx_*=Fx$. For $F$ closed, \Cref{prop:closed} gives $F=G$, proving
\eqref{eq:closed}. In particular $x_0\notin Y$, since $Hx_0$ is compact
and $H\ne G$. Thus $Y$ is proper.

Finally let $i=i_n$ and $z_n'=h_i(S_n)x_{n+1}$. By
\Cref{lem:area} and \eqref{eq:length},
\[
 \beta(z_n')\le C_0 e^{-2(S_n-R_n)}\le\frac{2C_0}{1+m_n}
 \longrightarrow0 .
\]
The points $h_i(S_n)x_*$ belong to $Y$. They are obtained from $z_n'$ by
matrices $h_i(S_n)B_{n+1}h_i(-S_n)$ tending to $I$, by \eqref{eq:limit}
and $2S_n\le p_{n+1}$. Hence \eqref{eq:beta} implies
$\beta(h_i(S_n)x_*)\to0$. This proves noncompactness.
\end{proof}

\pdfbookmark[1]{AI Declaration}{ai-declaration}
\subsection*{AI Declaration}
The construction and proof were discovered by OpenAI's GPT-6.3 Astra under the substantial direction of the author. The manuscript was written by OpenAI's GPT-6.3 Astra. The author takes full responsibility for the content.

\begingroup
\small
\bibliographystyle{alpha}
\bibliography{margulis}
\endgroup
\end{document}